\documentclass[11pt]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\VR}{\operatorname{VR}_{<}}
\newcommand{\colim}{\operatorname*{colim}}
\title{Countable integral Rips persistence on a positively curved sphere}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle

\begin{abstract}
An arbitrary countable sequence of finitely generated abelian groups and homomorphisms is realized in degree \(n+3\) of the open integral Vietoris--Rips filtration of a single positively curved conformal metric on \(S^n\), for \(n\ge10\). The scales increase to a finite positive scale at which the group is the direct limit; immediately above that scale the positive integral homology vanishes. The metric is arbitrarily close to round and may depend on the diagram. At one scale, all countable abelian groups can already be realized in degree \(n+2\) for \(n\ge6\). No uncountable group occurs as integral Rips homology of a separable metric space at a strict positive threshold.
\end{abstract}

\begin{theorem}\label{thm:telescope}
Let \(n\ge10\) and let \(A_1\to A_2\to\cdots\) be a sequence of finitely generated abelian groups. In any \(C^\infty\) neighborhood of the unit round metric there is a smooth positively curved conformal metric \(g\) on \(S^n\) and positive scales
\[
 r_1<r_2<\cdots<r_\infty<\arccos(-1/(n+1)),\qquad r_j\longrightarrow r_\infty,
\]
with natural identifications
\[
 H_{n+3}(\VR(S^n,g;r_j);\Z)\cong A_j,\qquad
 H_{n+3}(\VR(S^n,g;r_\infty);\Z)\cong\colim_j A_j .
\]
The inclusion maps correspond to the specified maps, all their composites, and the canonical direct-limit maps. All other positive-degree integral homology groups vanish at these scales. All positive-degree integral homology groups vanish at scales in some interval \((r_\infty,r_\infty+\epsilon)\).
\end{theorem}

\begin{theorem}\label{thm:range}
For \(n\ge6\), the exact range of \(H_{n+2}(\VR(S^n,g;r);\Z)\), allowing a positive scale \(r\) and a smooth positively curved conformal metric \(g\) in any prescribed \(C^\infty\) neighborhood of round, is the class of countable abelian groups. Each can occur with all other positive integral homology groups zero at \(r\), and with all positive integral homology zero on an interval immediately above \(r\).
\end{theorem}

The inequalities on diameters are strict throughout. Unlike the finite universal metric of \cite{MRN}, the metric in Theorem~\ref{thm:telescope} is allowed to depend on the countable diagram. Applying that theorem to the subgroups generated by successive finite prefixes of an enumeration realizes any countable abelian group in degree \(n+3\) at the accumulation scale when \(n\ge10\). Neither assertion imposes scale ratios or makes a claim for the closed Rips complex.

\section{Proper piecewise-linear models}

We first record two geometric observations. Suppose a countable complex is a succession of finite blocks, of dimension at most \(d\), sharing finite stage subcomplexes of dimension at most \(d-1\) only between consecutive blocks. Triangulate relative to the stages and make the stages full (induced) subcomplexes by one barycentric subdivision. Indeed a simplex after barycentric subdivision is a chain of nonempty original faces; if its vertices are all stage vertices, then the entire chain lies in that stage. The complex embeds properly and linearly by simplices in
\(\R^{2d+1}=\R\times\R^{2d}\),
with the \(j\)-th stage in \(x_1=j\), its adjacent block in \([j,j+1]\), and all transverse coordinates in \((-1,1)^{2d}\).
Indeed assign the nonstage vertices distinct first coordinates in the interiors of the relevant slabs. For a pair of simplices in a slab the union has at most \(2d+2\) vertices. If the first coordinates are not all equal, the rows of constants and first coordinates are independent, and the \(2d\) free transverse rows can complete the columns to affine independence. If all first coordinates are equal, either there is a single vertex or the simplices lie in the full stage, giving at most \(2d\) vertices; the transverse coordinates suffice again. Failure of independence is a proper closed algebraic condition in the corresponding finitely many transverse coordinates. A countable Baire intersection in the product of closed coordinate cubes contained in \((-1,1)^{2d}\) avoids all such failures. Adjacent slabs intersect only along the common stage faces, and finitely many slabs meet each compact region. This proves the embedding assertion.

There is an ambient, locally finite triangulation of uniformly bounded mesh in which this embedded complex, after subdivision, and all integral slices are subcomplexes. To see this, start with the unit cubical grid. In each top-dimensional cube choose a finite hyperplane arrangement whose induced polyhedral subdivision respects all its intersections with the embedded simplices; extend their affine-hull and relative-facet equations to affine equations in the ambient space. On each grid face take the common refinement of the restrictions from all incident top-dimensional cubes. On subfaces the refinements are compatible, since the incident set only increases. Triangulate the grid faces in order of dimension, extending the boundary triangulation and respecting the finite polyhedral refinement of each face by coning the boundary of every remaining cell from a relative interior point, in increasing dimension. Local finiteness and bounded mesh follow since every new simplex lies in a single grid cube.

For Theorem~\ref{thm:telescope}, realize \(A_j\) by a connected, simply connected finite polyhedron \(P_j\) with reduced homology concentrated in degree two. A finite wedge of two-spheres and mapping cones of positive-degree maps of two-spheres suffices by the structure theorem for finitely generated abelian groups. Hurewicz identifies \(\pi_2(P_{j+1})\) with \(H_2(P_{j+1};\Z)\). Thus each prescribed homomorphism is realizable: map the generator spheres to the corresponding classes and extend over the relation cells, since their attaching maps are null in the target. Use simplicial approximation to choose a piecewise-linear representative. Finite simplicial mapping cylinders are triangulable relative to their source and target \cite{Zeeman}; choose a common finite subdivision of the two triangulations at each joint stage and extend these subdivisions to the incident blocks by relative coning. The resulting locally finite mapping telescope \(K\) has dimension at most four. The initial subtelescope \(K_j\) through stage \(P_j\) deformation retracts onto \(P_j\); the maps under these identifications are the prescribed maps. The preceding embeddings give \(K\subset\R^9\), with \(K_j=K\cap\{x_1\le j\}\).

\section{A smooth realization of all strict sublevels}

We give the argument in ambient dimension \(k\), with the proper triangulated embedding and bounded mesh just constructed. Assign a simplex \(\sigma\subset K\) height \(H(\sigma)=-\eta_j\), where \(j\) is the first stage containing \(\sigma\), and \(\eta_j>0\) strictly decreases to zero. Give other nonempty vertex sets height zero and give the empty set a height below all the others. The heights are nondecreasing under inclusion. Let \(\lambda_i\) be the locally Lipschitz barycentric coordinate functions of the ambient triangulation. Fix \(0<a<b<c<1/(k+1)\) and a smooth nondecreasing function \(\theta\) equal to zero on \((-\infty,a]\) and one on \([b,\infty)\). At \(x\) select vertices independently with probabilities \(\theta(\lambda_i(x))\), and let \(P(x)\) be the mean height of the resulting set. At least one vertex is chosen with certainty. The function \(P\) is locally Lipschitz and is nondecreasing in each selection probability.

Put \(A(x)=\{i:\lambda_i(x)>c\}\), and let \(R(x)\) be the point whose barycentric coordinates are the normalized positive parts \((\lambda_i(x)-c)_+\). The normalization is bounded away from zero. On each compact set fix a bound \(L\) for the relevant coordinate Lipschitz constants in its closed unit neighborhood, and bound \(\lVert R(x)-x\rVert\) there. Choose a smooth radius \(0<\varepsilon(x)<1\) so small that at each \(x\), with a bound \(L\) valid on its closed unit ball,
\[
 L\varepsilon(x)<\min\{a/3,c-b\},\qquad
 L\lVert D\varepsilon(x)\rVert\,\lVert R(x)-x\rVert<a/3 .
\]
Such a function is obtained by taking a locally finite smooth partition of unity with relatively compact supports and multiplying its summands by positive constants: enumerate the summands and make their \(C^1\) bounds on each support less than the corresponding uniform permitted bound times \(2^{-i-1}\). For a nonnegative smooth kernel \(\kappa\) of integral one supported in the unit ball, set
\[
 S(x)=\int P(x+\varepsilon(x)z)\kappa(z)\,dz .
\]
The variable-scale kernel after the change of variables to \(y=x+\varepsilon(x)z\) is smooth in \(x\), with support on a locally fixed compact subset of \(y\)-space. Hence \(S\) is smooth. For \(x\) on a face \(\sigma\), every sampled point selects \(A(x)\) with certainty and selects no vertex outside \(\sigma\). In particular
\[
 H(A(x))\le S(x)\le H(\sigma).
\]
For each \(t\le0\) let \(K_{<t}\) be the union of simplices of height less than \(t\). Inclusion and \(R\) thus give maps \(K_{<t}\rightleftarrows\{S<t\}\). On the first space, the segment to \(R(x)\) stays in the original simplex.

For the other composite, flow along the locally Lipschitz field \(V=R-x\), which preserves the initial simplex. Indeed coordinates that vanish initially stay zero on their face by uniqueness, while each positive coordinate has derivative at least its negative and cannot reach zero in finite time. The trajectories are defined for all positive times since each stays in a compact simplex. For almost every \(z\), put \(y=x+\varepsilon(x)z\) in the interior of an ambient maximal simplex. This simplex contains \(A(x)\) as vertices, hence contains \(R(x)\). If \(a<\lambda_i(y)<b\), then \(i\notin A(x)\) and
\[
 D\lambda_i(y)[V(x)+D\varepsilon(x)[V(x)]z]
 =-\lambda_i(y)+D\lambda_i(y)[y-x]+
            D\lambda_i(y)[D\varepsilon(x)[V(x)]z]<0.
\]
Every other coordinate contributes zero to the probability derivative. Differentiation under the integral is justified by the local Lipschitz bound on \(P\) and the locally bounded derivatives of \(\varepsilon\). Monotonicity of the mean gives \(DS[V]\le0\). Along the flow, coordinates outside \(A(x_0)\) decay exponentially with initial value at most \(c\); fix a common time \(T\) after which they are less than \(a/3\). On the segment from the reached point to \(R(x_0)\), each such coordinate remains at most \(a/3\), and the smoothing perturbation raises it by less than \(a/3\). No such vertex is selected there, so \(S\le H(A(x_0))\le S(x_0)\) throughout that segment. This is a common homotopy for all these strict sublevels, including \(t=0\).

\section{The accumulation level}

Compactify by the diffeomorphism \(\psi(x)=x/\sqrt{1+\lVert x\rVert^2}\) to the open unit ball. Where \(P\) is nonzero, some certainly selected vertex belongs to \(K\). Bounded mesh and \(\varepsilon<1\) show that \(S\) is supported in a strip of bounded transverse width with \(x_1\) bounded below. In its slabs \(x_1\in[j,j+1]\), the kernel cannot see a height from a stage earlier than \(j-D\) for a single integer \(D\): a selected vertex in the kernel's simplex is within a fixed distance of \(x\), and every vertex of \(K_i\) has first coordinate at most \(i\). Thus \(\lvert P\rvert\le\eta_{j-D}\) there in the kernel when \(j>D\). All derivatives up to order \(j\) of \(S\circ\psi^{-1}\) on the corresponding compactified strip slab are bounded by \(C_j\eta_{j-D}\), for constants independent of the chosen heights; this follows by differentiating the smooth kernel and then applying the chain rule. Choose the heights strictly decreasing with
\(\eta_i\le 2^{-(i+D)^2}/(1+C_{i+D})\).
The derivatives decay faster than every power of the distance to the boundary, which has order \(j^{-2}\) in the strip. All other boundary directions are locally disjoint from the support. Extension by zero therefore gives a smooth function \(\widehat S\) flat on the boundary.

Choose a nonpositive smooth radial \(h\) equal to \(-1\) on the closed unit ball, increasing strictly through all values in \((-1,0)\) in an exterior annulus and identically zero beyond. Set \(F=h+\widehat S\). Below and at \(-1\), the strict sublevels are naturally identified up to homotopy with the corresponding sublevels of \(S\) using threshold \(t+1\). In particular \(\{F<-1\}\) captures the whole telescope and not the compactification point. For \(-1<t<0\), the sublevels are full open balls and hence contractible.

\section{Transfer to Rips complexes}

Apply the two comparison and prescription lemmas of \cite{MRN} to this smooth compactly supported nonpositive \(F\) on \(\R^9\); their dimension condition is \(9\le n-1\). They give a smooth positively curved conformal metric as close to round as prescribed, a \(\delta>0\), and simultaneous natural isomorphisms from the reduced homology of the nonempty sublevels \(\{F<t\}\) to that of \(\VR(S^n,g;R_*+\delta t)\), shifted by \(n+1\), where \(R_*=\arccos(-1/(n+1))\). These lemmas apply to every threshold in the negative observation interval, without requiring isolated critical values. Choose stage values strictly between \(-1-\eta_j\) and \(-1-\eta_{j+1}\). At \(t=-1\) the telescope is recovered. Every compact chain meets finitely many slabs, so its homology is the direct limit of the finite telescope homology, with the indicated canonical maps. All observed sublevels are connected; the other positive homology vanishes by the comparison, and the sublevels immediately above the endpoint are contractible. This proves Theorem~\ref{thm:telescope}.

\section{Exact range at one scale}

For the lower dimension in Theorem~\ref{thm:range}, fix a countable abelian group \(A\), freely present it as \(F_{\mathrm{ab}}/R_{\mathrm{ab}}\) with generators \(x_i\) indexed by positive integers (unused generators may be sent to zero), and choose a basis of the subgroup \(R_{\mathrm{ab}}\). Build a locally finite two-dimensional complex along a ray with integer stages. At stage \(j\) put a circle \(x_{i,j}\) for each \(i\le j\). In slab \([j,j+1]\), attach a two-cell for each \(i\le j\) with cellular boundary \(x_{i,j}-x_{i,j+1}\), using the ray edge to connect the basepoints. Assign each basis relator a separate slab whose left stage has all the needed generators, and attach a two-cell by a word giving that basis vector. These are finite piecewise-linear attachments: use a simplicial mapping cylinder of the boundary circle map and cap its source circle with a disk. This amounts to giving the cell an attaching collar and represents the same attaching space. The stages consist of graphs. The preceding construction applies in \(\R^5\), with the initially finished blocks through a stage giving \(K_j\).

The cellular duplication vectors are independent, by inspecting the first term of any finite linear combination for each fixed \(i\) and then proceeding along the ray; the quotient by them is the free abelian group on the \(x_i\). The relator columns then project to the chosen basis of \(R_{\mathrm{ab}}\). It follows that the cellular boundary in degree two is injective and its cokernel on one-cycles is \(A\). The ray is connected, and there are no higher cells. Thus the whole sublevel telescope at \(t=-1\) has reduced integral homology only \(H_1=A\). The Rips transfer in dimension \(n\ge6\) shifts it to degree \(n+2\) and proves the existence and adjacent vanishing assertions.

Finally let \(X\) be any separable metric space, \(X_0\subset X\) countable dense, and \(r>0\). The inclusion of strict Rips complexes on \(X_0\) and \(X\) induces an integral homology isomorphism. To prove surjectivity approximate the finitely many vertices supporting a cycle by vertices of \(X_0\); choose the perturbation smaller than a fixed fraction of the positive diameter slack of all its supporting simplices. The replacement and original maps are simplicially contiguous. To prove injectivity apply the same argument to a bounding chain, fixing its already prescribed boundary vertices in \(X_0\). The resulting countable complex has countable simplicial chain and homology groups. This proves the upper bound in Theorem~\ref{thm:range}.

\par\medskip\noindent AI tools used: ChatGPT
\end{document}